\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={The spectral cost of short cycles},pdfauthor={Mack Grenfell},pdfsubject={Unimodular graphs, spectral radius and local geometry},linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}

\usepackage{booktabs}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries The spectral cost of short cycles\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill 30 December 2026\par}
\vspace{13pt}
\small\textbf{Abstract.}
Let $G$ be an infinite unimodular random $d$-regular graph, $d\ge3$.
If a fraction $r$ of its vertices lie on simple cycles of length
$k$, how much larger must its walk spectral radius be than that
of the tree? We prove the sharp order $r(d-1)^{-k/2}$, with
constants depending only on $d$. In particular we answer the
loop question of Ab\'ert, Glasner and Vir\'ag over its full
feasible range. A test vector on a finite ball gives the lower
bound, also for finite graphs with an additive error
$O_d((\log n)^{-2})$.\par
\endgroup

\section{The spectral cost of a short cycle}
\label{sec:agv}

How much spectral slack can a local defect cost?
Ab\'ert, Glasner and Vir\'ag \cite[\S1.4, Problem~12]{agv-radius}
asked whether their linear dependence on loop density can be attained
on infinite unimodular regular graphs. They suggested retaining a loop
while unfolding the rest of a finite graph. We give an affirmative
answer for all feasible densities, and determine the dependence on cycle length up to constants
independent of that length. The lower bound uses a test on the ball
itself. It gives a finite version with an error of order
\((\log n)^{-2}\).

Throughout this section \(d=q+1\ge3\) is the degree,
\(s=\sqrt q\), and \(\rho_0=2s/d\).
A loop contributes one to the degree, the half-loop convention of
\cite[\S2]{agv-radius}. Edges come with reverses, and a half-loop is
its own reverse. Let \(g(v)\) be the length of a shortest simple
cycle through \(v\), including loops of length one and parallel pairs
of length two, with \(g(v)=\infty\) if none exists.
Write \(\rho(G)\) for the operator norm of simple walk on an infinite
graph and \(\lambda_2(G)\) for the second largest eigenvalue of simple
walk on a finite graph. A random rooted graph is unimodular if sending
nonnegative mass according to any isomorphism-invariant measurable
rule gives equal expected mass sent and received at the root. A uniform
root in a finite graph has this property.

\begin{theorem}\label{thm:agv-radius}
With constants depending only on \(d\), every infinite unimodular
random rooted \(d\)-regular graph satisfies
\begin{equation}\label{eq:agv-lower}
 \mathbb E q^{-g(o)/2}\le C_d \big(\mathbb E \rho(G)-\rho_0\big).
\end{equation}
For a finite \(d\)-regular graph of order \(n\ge2\) with uniform root,
\begin{equation}\label{eq:agv-finite}
 \mathbb E q^{-g(o)/2}
 \le C_d\big(\lambda_2(G)-\rho_0\big)_+
       +C_d(\log n)^{-2}.
\end{equation}
In either case, the probability that the induced radius-\(h\) ball
at the root contains a cycle is at most \(C_d q^h\) times the right
side of the respective estimate.

Conversely, for every \(k\ge1\) and \(0<r\le1\), there is an infinite
unimodular random rooted \(d\)-regular graph with
\[
 \Pr(g(o)=k)\ge r,\qquad
 \rho(G)\le \rho_0+C_d r q^{-k/2}.
\]
The unrooted graph can be taken deterministic and, for \(k\ge3\),
simple. For \(k=1\) the construction has one loop at each looped
vertex, answering Problem~12 at every probability density.
\end{theorem}

For example, in a finite Ramanujan graph the ball of radius
\(2\log_q\log n-\omega(1)\) at a uniform vertex is a tree with
probability tending to one. This does not settle the logarithmic
radius asked for in \cite[Problem~10]{agv-radius}. In the infinite
version the dependence \(q^h\) cannot be reduced in order: the
loop examples below have slack \(O_d(q^{-h})\) and every vertex
is within distance \(h\) of a loop.

\subsection{A test vector on a finite ball}
Let \(A\) denote adjacency, and fix a start \(x\) and large integer
\(R\). Regard the regular tree above \(x\) as paths starting at \(x\)
without immediate reversal. Vertices \(v\) of this tree project to
their endpoints \(\pi v\). Following a specified edge at the endpoint
appends it, or cancels the last step if the edge reverses that step.
The tree test at depth \(l\) is
\[
 a_l=q^{-l/2}\sin\!\left(\frac{\pi(l+4)}{R+8}\right)
 \quad(0\le l\le R),\qquad a_l=0\quad(l>R).
\]
Write \(a(v)=a_{|v|}\) and put
\(f_x(y)=(\sum_{\pi v=y}a(v)^2)^{1/2}\). Thus \(f_x\) is computable
on the rooted ball of radius \(R\), and
\(\|f_x\|_2^2=\|a\|_2^2\asymp_d R\).
Writing \(A_T\) for tree adjacency,
\begin{equation}\label{eq:agv-tree}
 \langle a,A_T a\rangle\ge(2s-C_d/R^2)\|a\|_2^2 .
\end{equation}
Indeed, write \(u_l=q^{l/2}a_l\). The squared norm is
\(u_0^2+(d/q)\sum_{l=1}^R u_l^2\), and the quadratic form is
\(2(d/s)\sum_{l=0}^{R-1}u_lu_{l+1}\). The endpoint squares
are \(O(R^{-2})\) and the sum of squared differences is \(O(1/R)\).

\paragraph{Loss in Cauchy--Schwarz.}
For any directed edge \(e:y\to z\), the map \(v\mapsto ve\) gives
a bijection from the fibre of \(y\) to that of \(z\).
On the first fibre put \(a_v=a(v)\), \(b_v=a(ve)\),
\(S=\sum_v a_v^2\), and \(P_e=\sum_v a_v^2\) over the nonempty
paths ending with the reverse of \(e\). If \(S>0\), then
\begin{equation}\label{eq:agv-gap}
 f_x(y) f_x(z)-\sum_v a_v b_v
 \ \ge\ c_d P_e(S-P_e)/S .
\end{equation}
Indeed on the support of \(a_v\) the ratio \(b_v/a_v\) is at most
\(5s/4\). It is at least \(4s/5\) for the paths counted by \(P_e\),
and at most \(5/(4s)\) for the others. These bounds follow from
concavity of sine starting at either endpoint of \([0,\pi]\), and
\(4s/5>5/(4s)\) even at \(q=2\). If \(f_x(z)>3s f_x(y)\) the
claim follows directly. If \(f_x(z)=0\) then \(P_e=0\) and
there is nothing to show. Otherwise use
\[
 S\sum_v b_v^2-\left(\sum_v a_v b_v\right)^2
 =\sum_{\{v,w\}}(a_v b_w-a_w b_v)^2 .
\]
Keep the pairs across the two classes and divide by
\(f_x(y)f_x(z)+\sum_v a_v b_v\le6s S\).
A zero fibre contributes no loss.

Sum \eqref{eq:agv-gap} over the edges out of \(y\).
As \(M=\sum_e P_e\le S\), the gain is at least
\(c_d (M-\max_e P_e)\).
In particular it dominates \(c_d\) times the sum of the smaller
squared weights in any disjoint pairs of nonempty paths in this
fibre with different final edges: each pair has a member outside a
largest class. Summing the gains over all \(y\) gives exactly
\(\langle f_x,A f_x\rangle-\langle a,A_T a\rangle\).

\paragraph{The price of a cycle.}
For each \(y\) with \(k=g(y)\le R/2\) use one shortest cycle through
it. Average over all choices to keep the rule invariant. From an
opposite vertex \(u\) take the two arcs to \(y\) of lengths
\(\lfloor k/2\rfloor,\lceil k/2\rceil\), averaging also over a tie
in the choice of \(u\). For every path without immediate reversal
from \(x\) to \(u\) of length \(R/4\le l\le R/2\) whose last edge
does not reverse either initial arc edge, append one arc or the other.
For \(k=1\) take \(u=y\), and append either nothing or the loop,
requiring that the prefix did not end with that loop.

For a fixed choice at \(y\) these are disjoint pairs with different
final edges. The last edge specifies which arc to remove, recovering
the prefix. Each smaller squared weight is at least
\(c_d q^{-l-k/2}\), since both depths lie away from the endpoints
of the sine interval. Send this latter weight from \(x\) to \(y\)
per eligible prefix, averaging over choices as above.
The sum over \(x\) of eligible prefix counts at a given \(l\) is at
least \((d-2)q^{l-1}\), by counting backwards. Hence the expected
gain at a random root \(x=o\), by mass transport, is at least
\[
 c_d R\,\mathbb E\big[q^{-g(o)/2}\mathbf1_{\{g(o)\le R/2\}}\big].
\]
All the tests have the same squared norm. Thus if
\(\Lambda_R(o)=\langle f_o,A f_o\rangle/(d\|f_o\|_2^2)\), then
\begin{equation}\label{eq:agv-local}
 \mathbb E\Lambda_R(o)\ge
 \rho_0+c_d\mathbb E q^{-g(o)/2}-C_d/R^2 ,
\end{equation}
using \(q^{-R/4}=O_d(R^{-2})\). For infinite graphs take
\(R\to\infty\) and use \(\Lambda_R(o)\le\rho(G)\).
In a finite graph the squared projection of the normalized test onto
constants is at most \(|B_R(o)|/n\ll_d q^R/n\). Take
\(R=\lfloor(\log_q n)/2\rfloor\), enlarging constants for small graphs.

If a ball contains a cycle, a non-tree edge in a breadth-first tree
gives a simple cycle through an ancestor \(y\) with
\(g(y)\le2(h-\operatorname{dist}(o,y))+1\).
Include loops as non-tree edges. Each possible \(y\) can certify this
inequality for at most \(C_d q^{h-g(y)/2}\) centres, by the volume
bound. Mass transport proves the ball assertion.

\subsection{Graphs attaining the bound}
We now build the graphs in the converse. The construction gives a
particular form of the partial unfolding suggested in
\cite[\S1.4]{agv-radius}.

\paragraph{The finite piece.}
Its centre is one vertex carrying a half-loop if \(k=1\), or a
cycle of length \(k\) if \(k\ge2\), allowing the two parallel edges
at \(k=2\). Attach trees to use all the remaining degree at each
central vertex, and then give each new vertex \(q\) children until
distance \(H\) from the centre. At distance \(H\) leave the remaining
degree as unpaired edge ends. For \(H=0\) these are just the unused
ends at the centre. Let \(m\ge2\) be the total number of such ends.

Take a tree of degree \(m\) with its edges coloured so that every
colour occurs once at each vertex. Replace each vertex by a copy of
the piece, joining corresponding ends across each tree edge, with
one colour for each end. Every joining edge is a bridge.
Root uniformly inside one designated piece. This is unimodular:
the coloured tree is the Cayley graph of a free product of \(m\)
groups of order two, with generators labelling the edges.
Translation by the inverse of a piece index interchanges a sum over
destinations with a sum over sources after summing over the root
positions in the designated piece. More explicitly, with piece
indices \(1,g\) and internal positions \(i,j\), the invariant mass
from \((1,i)\) to \((g,j)\) equals that from \((g^{-1},i)\)
to \((1,j)\). Sum over \(g,i,j\) and divide by the piece size.

The fraction of central vertices is
\[
 r_H=
 \begin{cases}
 \displaystyle \left(1+q\frac{q^H-1}{q-1}\right)^{-1},&k=1,\\[4pt]
 q^{-H},&k\ge2 .
 \end{cases}
\]
It equals \(\Pr(g(o)=k)\). Taking the largest \(H\ge0\) with
\(r_H\ge r\) gives \(q^{-H}\asymp_d r\).

\paragraph{The response at one end.}
Pick one end to receive an exterior neighbour of value one.
At every other free end temporarily prescribe an exterior neighbour
of value \(1/s\) times the incident vertex value. Find positive values
inside the piece whose neighbour sum at every vertex equals \(2s\)
times its value. Denote the value at the receiving vertex by \(x_H\).

First consider \(H=0\). Write \(A_c\) for central adjacency and
\(D_c\) for the diagonal of unused degrees. With \(e\) the receiving
coordinate set \(B=2sI-A_c-D_c/s\).
The equation for the vector of values \(w\) is
\[
 (B+s^{-1} ee^\top)w=e,\qquad
 w=\frac{B^{-1}e}{1+G/s},\qquad G=e^\top B^{-1}e .
\]
For the half-loop \(B=s-1>0\), so
\(x_0=1/(s+1/s-1)\). For a cycle,
\(B=(s+1/s)I-A_c\), whose inverse is positive, and
\[
 G=\frac1{s-1/s}\frac{1+s^{-k}}{1-s^{-k}} .
\]
Indeed the inverse kernel on the line is
\(s^{-|j|}/(s-1/s)\), checked by its recurrence. Sum it over
translates by \(k\), which also gives the double edge for \(k=2\).
Thus \(x_0=G/(1+G/s)\) and in all cases
\[
 1/s<x_0<s,\qquad
 \frac{x_0-1/s}{s-x_0}\le C_d s^{-k}.
\]
Here for cycles the limiting value \(G=(s-1/s)^{-1}\) corresponds
to \(x_0=1/s\), and the largest \(G\) occurs at \(k=2\).

For positive depth follow the unique branch from the receiving leaf
to the centre. At every side branch assign the outward ratio \(1/s\).
The remaining inward neighbour at the receiving leaf has ratio
\(x_{H-1}\), by the smaller problem and homogeneity. The other
\(q-1\) neighbours apart from the exterior input have ratio \(1/s\).
This constructs all values recursively and gives
\[
 x_H=\frac1{s+1/s-x_{H-1}},\qquad
 \frac{x_H-1/s}{s-x_H}=q^{-H}\frac{x_0-1/s}{s-x_0}.
\]
In particular \(0<x_H-1/s\le C_d q^{-H}s^{-k}\).

\paragraph{Joining the pieces.}
Orient the tree of pieces towards a fixed end at infinity so each
piece has a unique parent. Its parent edge supplies the input.
Scale the positive solution on every piece so that the input equals
the actual value at the adjoining vertex in its parent.
These positive scalings exist: choose one piece's scale, and propagate
along the unique paths in the tree, multiplying or dividing by the
required positive ratios. On every edge to a child piece the actual
exterior ratio is \(x_H\) in place of the provisional \(1/s\).
Thus the assembled function \(w>0\) satisfies
\[
 Aw\le(2s+d(x_H-1/s))w .
\]
For finitely supported \(f\), sum
\[
 2|f(u)f(v)|\le f(u)^2w(v)/w(u)+f(v)^2w(u)/w(v)
\]
over ordinary edges and count half-loops directly. This bounds the
adjacency norm by \(2s+d(x_H-1/s)\). Divide by \(d\).
\hfill\(\square\)

If loop density denotes the expected \emph{number} of half-loops
at the root, the same linear statement holds for the remaining
feasible densities \(1<r\le d-2\): take the line with \(d-2\)
half-loops per vertex. No higher density is possible in an infinite
connected unimodular graph. Indeed mark vertices independently with
probability \(\varepsilon>0\), and let each unmarked vertex select a
neighbour closer to the nearest mark, uniformly in case of ties.
There is almost surely a mark, and no edge is selected twice.
By mass transport the expected ordinary degree is at least
\(2(1-\varepsilon)\). Now let \(\varepsilon\downarrow0\).

\paragraph{Related results.}
The question originated in 2011 as Problem~13 in \cite{agv-radius}.
We use the numbering of the 2015 revision. Theorem~1 and the
unimodular bound (1) there give the linear benchmark in the density
of fixed-length nontrivial walks. For length one this is the expected
number of half-loops. For larger $k$ our statistic records membership
in a simple cycle, without multiplicity. The bound for a cycle of
length $k$ follows from $g(o)\le k$ on that event.
Lyons and Peres \cite{lp-cycles} answer the different question of
sampling along the walk at exact Ramanujan radius, Problem~11 in
that revision. Huang and Rahman \cite{hr} study local limits with
a prescribed universal cover. Here the construction estimates the
excess over the tree value at positive defect densities.

\noindent{\footnotesize Preprint generated by OpenAI Codex under
Mack Grenfell's direction. Independent AI reviews and numerical tests
cover selected arguments and identities. No human verification or
peer review is claimed.}

\begin{thebibliography}{9}\small\raggedright
\bibitem{agv-radius} M. Ab\'ert, Y. Glasner and B. Vir\'ag.
\href{https://doi.org/10.1214/14-AOP937}{The measurable Kesten theorem}.
Ann. Probab. 44 (2016), no. 3, 1601--1646.
\href{https://arxiv.org/pdf/1111.2080v3\#page=7}{Problem 12, revision 3, p.~7}.
\bibitem{hr} B. Huang and M. Rahman.
\href{https://arxiv.org/abs/1807.06034}{On the local geometry of graphs in terms of their spectra}. 2018.
\bibitem{lp-cycles} R. Lyons and Y. Peres.
\href{https://arxiv.org/abs/1310.0489}{Cycle density in infinite Ramanujan graphs}.
Ann. Probab. 43 (2015), 3337--3358.
\end{thebibliography}
\end{document}